\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{placeins}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{plum}{HTML}{633B85}
\definecolor{wine}{HTML}{78283A}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=pine,
  urlcolor=wine,
  pdftitle={Exponentially Sharpened All-Octant Non-Distillability Gaps and Double-Circulant Obstructions for Single-Qubit T-Type Magic-State Distillation},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\STAB}{\mathrm{STAB}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ket}[1]{\lvert #1 \rangle}

\newcommand{\proj}[1]{\lvert #1 \rangle\!\langle #1 \rvert}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\DeclareUrlCommand\code{%
  }

\title{\bfseries\Large Exponentially Sharpened All-Octant Non-Distillability Gaps and Double-Circulant Obstructions for Single-Qubit $T$-Type Magic-State Distillation}
\author{Samuil Petkov\\[2pt]
\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{\small 21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Magic-state distillation uses several noisy qubits to prepare a cleaner one. For a fixed number $n$ of inputs, some states outside the stabilizer octahedron are still too noisy for this procedure. We give an explicit bound on the width of this region in every direction with three nonzero Bloch coordinates. Along the body diagonal, let $F$ be the sum of the three absolute coordinates. The octahedron ends at $F=1$. The obstruction persists for $0<F-1\le 4/(5n\,2^n)$ when $n\ge2$.

We also examine a specific family of protocols obtained by shortening double-circulant codes. For the $6{,}322$ representatives studied, with up to 29 input qubits, none increases the absolute polarization along the diagonal up to the five-qubit threshold $\sqrt{3/7}$. This second result holds on an entire interval of input polarizations. It leaves open whether other codes can lower the threshold.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 81P68. Secondary 81P45, 94B05.\par
\noindent\textit{Keywords.} Magic-state distillation, stabilizer codes, Bravyi--Kitaev threshold, binary symplectic subspaces, Hermitian self-dual quaternary codes, Lean~4 formalization.\par}

\section{Introduction and main results}
\label{sec:intro}

A common way to implement a logical gate is to apply separate gates to the physical qubits of a code block. For a code that detects arbitrary single-qubit errors, these transversal operations cannot supply a universal gate set~\cite{EastinKnill09}. One alternative is to prepare an extra qubit in a suitable state and consume it during the computation. Imperfect preparation then raises a quantitative question. How noisy can these extra qubits be if we want to obtain a purer one from a fixed number of copies?

We use the operations of the stabilizer formalism~\cite{GottesmanThesis}. A Pauli operator on several qubits is a tensor product of the identity and the three single-qubit Pauli matrices, up to a phase. A Clifford unitary maps Pauli operators to Pauli operators under conjugation. Stabilizer states are prepared from computational basis states by Clifford operations. We also allow Pauli measurements, later choices conditioned on their outcomes and the selection of particular outcomes. In \emph{magic-state distillation}~\cite{BK05} these operations act on noisy copies of a state outside the convex hull of stabilizer states. The aim is to approach a pure target by repeating a successful reduction. The number of inputs and outputs depends on the code. For example, Meier, Eastin and Knill use a four-qubit code~\cite{MEK}. Here we study reductions with one output.

Represent a single-qubit density operator in the Pauli basis as $\rho = \frac{1}{2}(I + B_X X + B_Y Y + B_Z Z)$ with Bloch vector $\vec{B}(\rho) = (B_X, B_Y, B_Z) \in \R^3$ ($\norm{\vec{B}}_2 \le 1$). The convex hull of the six single-qubit Pauli eigenstates forms the \emph{stabilizer octahedron} $\STAB_1$, characterized by the $\ell_1$-norm inequality
\[
  F(\rho) := \abs{B_X} + \abs{B_Y} + \abs{B_Z} \le 1.
\]
Two distinguished families of single-qubit target states sit outside $\STAB_1$: the $H$-type equatorial states along the octant edges (for example $B_Y = 0$, $B_X = B_Z = r/\sqrt{2}$), and the $T$-type diagonal states
\[
  \rho_T(r) := \frac{1}{2}\!\left(I + \frac{r}{\sqrt{3}}(X + Y + Z)\right),
  \qquad F(\rho_T(r)) = \sqrt{3}\,r,
\]
whose pure target $\ket{T}$ lies at $r = 1$ and whose intersection with $\partial\STAB_1$ lies at $r_{\STAB} = 1/\sqrt{3} \approx 0.577350$.

Along the $H$-type axis, Reichardt~\cite{Reichardt05} proved that magic-state distillation reaches the exact stabilizer boundary $F(\rho) > 1$ using the seven-qubit Calderbank--Shor--Steane (CSS) code $[[7,1,3]]$; low-overhead CSS and triorthogonal constructions later lowered the asymptotic copy cost of $H$-type distillation~\cite{BravyiHaah12}. Along the $T$-type diagonal ray, by contrast, a sharp gap persists. Bravyi and Kitaev~\cite{BK05} showed that the five-qubit stabilizer code $[[5,1,3]]$ distills $\ket{T}$ whenever $r > r_5 := \sqrt{3/7} \approx 0.654654$ (error rate $\epsilon = (1 - r)/2 < (1 - \sqrt{3/7})/2 \approx 0.172673$), leaving the open interval $r \in (1/\sqrt{3}, \sqrt{3/7}]$. Understanding whether states in this window are distillable---or represent \emph{bound magic states} that remain non-stabilizer and contextual~\cite{Veitch14,Howard14} yet resist finite Clifford protocols---is a central open problem in fault-tolerant quantum computation.

\paragraph{Prior obstructions and context.}
Campbell and Browne~\cite{CB09,CB10} proved qualitatively that for every fixed block size $n \ge 2$ and every open-octant direction ($B_X B_Y B_Z \neq 0$), a nonzero band above the octahedron face $F(\rho) = 1$ cannot be distilled by any $n$-to-$1$ Clifford reduction; they also established the Kraus branch-unpacking theorem reducing arbitrary Clifford reductions (with stabilizer ancillas, classical randomness, and postselection) to convex mixtures of stabilizer states and single-code $n$-to-$1$ stabilizer reductions~\cite{CB09}. Sethi~\cite{Sethi26} derived the first explicit quantitative bound for all $n$-to-$1$ reductions, establishing $F(\rho) - 1 < 8/(144^n - 4)$ on the $T$-ray. Using invariant-polytope methods, Titov~\cite{Titov270} proved that beating $r_5$ requires at least $n \ge 12$ inputs and linear rank-width at least $4$, and ruled out beating $r_5$ in branching stabilizer protocols with link widths at most~$3$. Huang~\cite{Huang4101} obtains a sharper bound by estimating how far the output of a stabilizer projection lies inside a face of the octahedron. To compare rates of decay, write $\vec w$ for the three absolute Bloch coordinates divided by their sum and $w_{\max}$ for their largest entry. The exponential factor in Huang's estimate has base $(1-w_{\max})/(1+\|\vec w\|_2)$.

\paragraph{Two forms of the obstruction.}
Fix a direction in the Bloch ball with all three coordinates nonzero. Increasing the radius along this direction, we first cross a face of the octahedron at $F=1$. Theorem~\ref{thm:gap} gives a further interval in which a reduction on at most $n$ inputs cannot distill the target. On the diagonal this interval extends to $F-1=4/(5n\,2^n)$. Its width decreases with $n$. Thus the result does not give a single positive gap valid for arbitrarily large codes.

The estimate comes from counting Pauli operators with prescribed weights (Lemma~\ref{lem:pauli-weight}). In the notation introduced below, the exponential factor has base $(1-w_{\max})/(1+w_{\max})$. Replacing $\|\vec w\|_2$ by $w_{\max}$ in the denominator increases this base in every open octant. On the diagonal it increases from $1-1/\sqrt{3}$ to $1/2$. Section~\ref{sec:thm1} compares the resulting finite bounds with those of Huang.

For a fixed code we can ask a stronger question. Is there \emph{any} input polarization below the five-qubit threshold that the code increases? In Section~\ref{sec:thm2} we study codes over the field of four elements~\cite{CRSS98,MOSW78,Gulliver00}. Starting with two blocks of cyclically shifted rows and then removing a coordinate gives a family of candidate reductions. Their signed weight enumerators encode the output polarization as a rational function~\cite{Rall17,KP25,ZJdS26}. We check the resulting polynomial inequalities on the full interval. Section~\ref{sec:empirical} reports a separate numerical search outside this family.
Neither theorem resolves whether the exact threshold $r^*$ equals $1/\sqrt{3}$; that question remains open.

\section{Pauli operators, stabilizer codes and the five-qubit example}
\label{sec:prelim}

We use two ways of describing the same operator. Its matrix acts on the qubits. Its binary label records which Pauli matrix acts at each site and forgets the overall phase. The advantage of the second description is that one can test commutation by a bilinear form. We return to the signs when calculating the output of a code.

Let $I, X, Y, Z$ denote the single-qubit Pauli matrices with $Y = iXZ$ and $X^2 = Y^2 = Z^2 = I$. Modulo phase, $n$-qubit Pauli operators are indexed by the $2n$-dimensional $\F_2$-vector space $\mathcal{V}_n := (\F_2^2)^n$, where each single-qubit slot encodes $(0,0) \leftrightarrow I$, $(1,0) \leftrightarrow X$, $(0,1) \leftrightarrow Z$, and $(1,1) \leftrightarrow Y$, equipped with the nondegenerate binary symplectic form
\[
  \langle u, v \rangle_{\mathrm{sp}} := \sum_{j=1}^n \bigl(u_{j,1} v_{j,2} + u_{j,2} v_{j,1}\bigr) \in \F_2.
\]
Two Hermitian Pauli strings $\sigma(u), \sigma(v)$ commute if and only if $\langle u, v \rangle_{\mathrm{sp}} = 0$. Explicitly, $\sigma(u)\sigma(v) = i^{\varphi(u,v)} \sigma(u + v)$, where $\varphi(u,v) = \sum_{j=1}^n \varphi_1(u_j, v_j) \in \Z/4\Z$ is the additive multiplication phase cocycle ($\varphi_1(X,Z) = 3$, $\varphi_1(Z,X) = 1$, $\varphi_1(X,Y) = 1$, $\varphi_1(Y,X) = 3$, $\varphi_1(Y,Z) = 1$, $\varphi_1(Z,Y) = 3$, and $0$ on commuting pairs). Because $\varphi(u,v) \bmod 2 = \langle u, v \rangle_{\mathrm{sp}}$, commuting Pauli strings have $\varphi(u,v) \in \{0, 2\}$ and real multiplication sign $\eta(u,v) := i^{\varphi(u,v)} \in \{\pm 1\}$.

\begin{definition}[Isotropic subspaces and signed stabilizer groups]
A linear subspace $S \le \mathcal{V}_n$ is \emph{isotropic} if $\langle u, v \rangle_{\mathrm{sp}} = 0$ for all $u, v \in S$. A \emph{signed stabilizer group} $G = (S, s)$ on $n$ qubits consists of an isotropic subspace $S \le \mathcal{V}_n$ together with a sign function $s \colon S \to \{\pm 1\}$ satisfying $s(0) = 1$ and $s(u + v) = \eta(u,v) s(u) s(v)$ for all $u, v \in S$. Equivalently, $\{s(u)\sigma(u) : u \in S\}$ is an abelian subgroup of the $n$-qubit Pauli group excluding $-I$ and projecting injectively onto $S$. Its code-space projector is $\Pi_S := 2^{-\dim S} \sum_{u \in S} s(u)\sigma(u)$.
\end{definition}

For a rank-$(n-1)$ signed stabilizer group $G = (S, s)$, the symplectic orthogonal complement $S^\perp := \{v \in \mathcal{V}_n : \langle u, v \rangle_{\mathrm{sp}} = 0\ \forall u \in S\}$ has dimension $n + 1$. A \emph{logical Pauli triple} $L = (\bar{X}, \bar{Y}, \bar{Z})$ consists of Hermitian signed Paulis $\bar{X} = s_X \sigma(u_X)$ and $\bar{Z} = s_Z \sigma(u_Z)$ with $u_X, u_Z \in S^\perp$, $\langle u_X, u_Z \rangle_{\mathrm{sp}} = 1$, and $\bar{Y} := i\bar{X}\bar{Z} = s_Y \sigma(u_X + u_Z)$, where $s_Y = i^{1 + \varphi(u_X, u_Z)} s_X s_Z \in \{\pm 1\}$. An $n$-to-$1$ \emph{stabilizer reduction} projects an $n$-qubit input $\rho_{\mathrm{in}}$ onto $\Pi_S$ and decodes the two-dimensional code space via $L$ to a single qubit. For each facet sign $\vec{\epsilon} = (\epsilon_X, \epsilon_Y, \epsilon_Z) \in \{\pm 1\}^3$, define the octahedron-facet witness
\begin{equation}
\label{eq:witness}
  W_{\vec{\epsilon}}(\bar{X}, \bar{Y}, \bar{Z}) := I - \epsilon_X \bar{X} - \epsilon_Y \bar{Y} - \epsilon_Z \bar{Z}.
\end{equation}
For an unnormalized single-qubit Hermitian operator $\tilde{\rho}' = \frac{1}{2}(A_0 I + A_X X + A_Y Y + A_Z Z)$, one has
\[
  \min_{\vec{\epsilon} \in \{\pm 1\}^3} \Tr\bigl(W_{\vec{\epsilon}}(X,Y,Z)\tilde{\rho}'\bigr) = A_0 - \abs{A_X} - \abs{A_Y} - \abs{A_Z} > 0
\]
if and only if $A_0 > 0$ and $\tilde{\rho}'/A_0 \in \operatorname{int}(\STAB_1)$.

\paragraph{Positive control: the five-qubit code $[[5,1,3]]$.}
Consider the Bravyi--Kitaev code $[[5,1,3]]$ with stabilizer generators $\langle XZZXI, IXZZX, XIXZZ, ZXIXZ \rangle$ and logicals $\bar{X} = X^{\otimes 5}$, $\bar{Z} = Z^{\otimes 5}$, and $\bar{Y} = i\bar{X}\bar{Z} = i(-i)^5 Y^{\otimes 5} = +Y^{\otimes 5}$. Projecting $\rho_T(r)^{\otimes 5}$ ($a = r/\sqrt{3}$, $u = a^2 = r^2/3$) yields heralding trace $P_I(u) = 1 + 15u^2$ (times $2^{-4}$) and raw decoded Bloch coordinates
\[
  b_X = b_Y = b_Z = -\frac{a\,P_X(u)}{P_I(u)} = -\frac{2r^3(5 - r^2)}{\sqrt{3}(5r^4 + 3)},
  \qquad P_X(u) := 10u - 6u^2.
\]
Applying the explicit single-qubit Clifford $C_{\mathrm{out}} := H Y$, which sends $(x, y, z) \mapsto (-z, -y, -x)$, restores the positive $T$-ray with output polarization $r_{\mathrm{out}}(r) = 2r^3(5 - r^2)/(5r^4 + 3)$. Because
\[
  P_I(u) - P_X(u) = (1 - 7u)(1 - 3u),
\]
the exact distillation threshold is $u_* = 1/7$, i.e., $q_* := 3u_* = 3/7$ and $r_5 = \sqrt{3/7}$ (verified symbolically, via $32 \times 32$ dense matrix contraction, via exact Sturm isolation, and in Lean as \code{bk_threshold_exact}).

\section{Isotropic Pauli weight bound}
\label{sec:lemma1}

The weight of a Pauli string counts its nonidentity factors. The weighted sum below keeps more information. A factor $X$, $Y$ or $Z$ contributes its own coefficient, while the identity contributes one. Thus two strings of the same weight can contribute different amounts. This distinction is essential away from the diagonal of the Bloch ball.

For each qubit $j \in \{1, \dots, n\}$, let $\vec{w}_j = (w_{j,X}, w_{j,Z}, w_{j,Y}) \in \R_{\ge 0}^3$ satisfy $w_{j,X} + w_{j,Z} + w_{j,Y} = 1$, and set $w_j(I) := 1$, $w_j(P) := w_{j,P}$ for $P \in \{X, Z, Y\}$. For any subspace $S \le \mathcal{V}_n$, define the Pauli weight sum
\[
  W_{\vec{w}}(S) := \sum_{u \in S} \prod_{j=1}^n w_j(u_j),
\]
and let $w_{\max} \ge 0$ be any common upper bound satisfying $\max\{w_{j,X}, w_{j,Z}, w_{j,Y}\} \le w_{\max}$ for every $j$.

\begin{lemma}[Isotropic Pauli weight bound; Lean: \code{pauliWeightSum_bounds}]
\label{lem:pauli-weight}
Let $n \ge 0$ and let $S \le \mathcal{V}_n$ be an \emph{isotropic} binary symplectic subspace of dimension $k = \dim_{\F_2} S$.
\begin{enumerate}[label=(\arabic*),nosep]
  \item \emph{(General bound.)} $W_{\vec{w}}(S) \le (1 + w_{\max})^k$.
  \item \emph{(Weight-$\ge 2$ sharpening.)} If $S$ contains no element of Pauli support weight~$1$ and $k \ge 1$, then
  \[
    W_{\vec{w}}(S) \le (1 + w_{\max})^{k-1}(1 + w_{\max}^2).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (1) and (2) simultaneously by induction on $n$ over all admissible dimensions $k$. For $n = 0$, $S = \{0\}$, $k = 0$, and $W_{\vec{w}}(S) = 1 = (1 + w_{\max})^0$ while (2) is vacuous. Assume $n \ge 1$ and the result holds on $n - 1$ qubits. Let $\pi_1 \colon S \to \F_2^2$ denote restriction to qubit~$1$, with image $R := \pi_1(S)$ and kernel-tail $K := \{v \in \mathcal{V}_{n-1} : (0, v) \in S\}$. By rank-nullity, $\dim R + \dim K = k$, and $K$ is isotropic on $n - 1$ qubits with no weight-$1$ elements whenever $S$ has none. Writing $\vec{w}' := (\vec{w}_2, \dots, \vec{w}_n)$, expand
\[
  W_{\vec{w}}(S) = W_{\vec{w}'}(K) + \sum_{L \in \{X,Z,Y\}} w_{1,L} W_L,
  \qquad W_L := \sum_{\substack{u \in S \\ u_1 = L}} \prod_{j=2}^n w_j(u_j).
\]

\emph{Case 0 ($\dim R = 0$).} Every $u \in S$ satisfies $u_1 = 0$, so $W_{\vec{w}}(S) = W_{\vec{w}'}(K)$ with $\dim K = k$; both (1) and (2) follow immediately from the induction hypothesis on $K$.

\emph{Case A ($\dim R = 1$).} Here $R = \{0, L\}$ for a unique $L \neq 0$, $\dim K = k - 1$, and there exists $g = (L, t) \in S$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Subcase A1 ($t \in K$).} Then $(L, 0) = g + (0, t) \in S$ has weight~$1$, excluding hypothesis~(2). Shifting by $g$ gives $W_L = W_{\vec{w}'}(K)$, so $W_{\vec{w}}(S) = (1 + w_{1,L}) W_{\vec{w}'}(K) \le (1 + w_{\max})(1 + w_{\max})^{k-1} = (1 + w_{\max})^k$.
  \item \emph{Subcase A2 ($t \notin K$).} Then $H := K \oplus \F_2 t \le \mathcal{V}_{n-1}$ is isotropic of dimension $k$ (since $(0, k_1) + c_1 g$ and $(0, k_2) + c_2 g$ commute in $S$ and have equal or zero first coordinates), and $W_L = W_{\vec{w}'}(H) - W_{\vec{w}'}(K)$. Because $1 - w_{1,L} \ge 0$ and $w_{1,L} \ge 0$, applying part~(1) of the induction hypothesis to $K$ and $H$ yields
  \[
    W_{\vec{w}}(S) = (1 - w_{1,L}) W_{\vec{w}'}(K) + w_{1,L} W_{\vec{w}'}(H)
    \le (1 + w_{\max})^{k-1}(1 + w_{1,L} w_{\max}).
  \]
  Using $w_{1,L} \le w_{\max}$ gives $1 + w_{1,L} w_{\max} \le 1 + w_{\max}^2$ (proving~(2)), while $w_{1,L} \le 1$ gives $1 + w_{1,L} w_{\max} \le 1 + w_{\max}$ (proving~(1) without requiring $w_{\max} \le 1$).
\end{itemize}

\emph{Case B ($\dim R = 2$).} Then $R = \F_2^2$ and $\dim K = k - 2$ (so $k \ge 2$). Choose $g_L = (L, t_L) \in S$ for each $L \in \{X, Z, Y\}$. Necessarily $t_L \notin K$: otherwise $(L, 0) \in S$ would anticommute with $g_{L'}$ for $L' \neq L$, contradicting isotropy of $S$. Hence each $H_L := K \oplus \F_2 t_L$ is isotropic of dimension $k - 1$, and $W_L = W_{\vec{w}'}(H_L) - W_{\vec{w}'}(K)$. Since $w_{1,X} + w_{1,Z} + w_{1,Y} = 1$, the $W_{\vec{w}'}(K)$ terms cancel identically:
\[
  W_{\vec{w}}(S) = \sum_{L \in \{X,Z,Y\}} w_{1,L} W_{\vec{w}'}(H_L)
  \le \sum_{L \in \{X,Z,Y\}} w_{1,L} (1 + w_{\max})^{k-1}
  = (1 + w_{\max})^{k-1}.
\]
Because $w_{\max} \ge 0$, multiplying by $1 \le 1 + w_{\max}$ proves~(1), and multiplying by $1 \le 1 + w_{\max}^2$ proves~(2).
\end{proof}

\begin{remark}[Necessity of isotropy]
The isotropy hypothesis in Lemma~\ref{lem:pauli-weight} cannot be omitted. On $n = 1$ with uniform weights $\vec{w} = (1/3, 1/3, 1/3)$ ($w_{\max} = 1/3$), the non-isotropic full space $\mathcal{V}_1 = \langle X_1, Z_1 \rangle$ ($k = 2$) satisfies $W_{\vec{w}}(\mathcal{V}_1) = 1 + 1/3 + 1/3 + 1/3 = 2 > 16/9 = (1 + 1/3)^2$ (formalized in Lean as \code{nonisotropic_violates_bound}). Likewise, allowing $-I$ in an abelian Pauli subgroup without passing to isotropic label subspaces would yield $W(\{I, -I\}) = 2 > 4/3 = 1 + 1/3$.
\end{remark}

\begin{corollary}[Normalized projector bound; Lean: \code{projector_trace_weight_bound}]
\label{cor:proj-bound}
For every $n \ge 2$ and every weight-$\ge 2$ isotropic subspace $S \le \mathcal{V}_n$ of dimension $n - 1$,
\[
  2^{-(n-1)} W_{\vec{w}}(S) \le \frac{1 + w_{\max}^2}{2}\left(\frac{1 + w_{\max}}{2}\right)^{n-2}.
\]
\end{corollary}

\begin{remark}[Sharpness of $n \ge 2$]
The condition $n \ge 2$ is sharp: for $n = 1$ and $0 < w_{\max} < 1$, the trivial subspace $S = \{0\}$ has $2^0 W_{\vec{w}}(\{0\}) = 1$, whereas $(1 + w_{\max}^2)/(1 + w_{\max}) < 1$.
\end{remark}

\section{Distance from an octahedron face and the distillation bound}
\label{sec:thm1}

The proof starts with an input exactly on a face of the octahedron. We first bound how far the projected output lies from the supporting plane of a face. We then move the input slightly outwards and bound the corresponding change of the output. As long as that change is smaller than the initial margin, the output stays on the allowed side of the plane.

Fix an open positive-face state $\rho_+ = \frac{1}{2}(I + w_X X + w_Y Y + w_Z Z)$ with $w_X, w_Y, w_Z > 0$ and $w_X + w_Y + w_Z = 1$, and define
\begin{gather*}
  m := \min\{w_X, w_Y, w_Z\} \in (0, 1/3], \qquad
  w_{\max} := \max\{w_X, w_Y, w_Z\} \in [1/3, 1), \\
  M := \frac{1 - w_{\max}}{2} \in [m, 1/3].
\end{gather*}
Let $\rho_- := \frac{1}{2}(I - w_X X - w_Y Y - w_Z Z)$ denote the antipodal face state. A signed stabilizer group $G = (S, s)$ on $n$ qubits is \emph{fully supported} if for every qubit $j \in \{1, \dots, n\}$ there exists $u \in S$ with $u_j \neq 0$.

\subsection{Product-stabilizer bounds and self-contained face-depth proof}

To keep both this paper and the Lean formalization completely self-contained, we prove Xiao Huang's sharp face-depth bound~\cite{Huang4101} from first principles via a unified product-stabilizer witness estimate.

\begin{lemma}[Unified product-stabilizer witness bounds]
\label{lem:unified-stab}
Let $G = (S, s)$ be any signed stabilizer group on $n$ qubits, $L = (\bar{X}, \bar{Y}, \bar{Z})$ any logical Pauli triple for $G$, and $\vec{\epsilon} \in \{\pm 1\}^3$ (Lean: \code{witnessTrace_signed_face_bounds}). For every product state $\sigma = \bigotimes_{j=1}^n \sigma_j$ with $\sigma_j \in \STAB_1$ (in particular, $\sigma_j \in \{\rho_+, \rho_-\}$),
\[
  0 \le \Tr(\Pi_S W_{\vec{\epsilon}} \sigma) \le 2\Tr(\Pi_S \sigma).
\]
\end{lemma}

\begin{proof}
Since every state in $\STAB_1$ is a convex combination of the six Pauli eigenstates $\proj{\pm_P}$, multilinearity reduces the claim to product Pauli eigenstates $\sigma_A = \bigotimes_{j=1}^n \frac{1}{2}(I + a_j \sigma(p_j))$ ($p_j \neq 0$, $a_j \in \{\pm 1\}$). Its stabilizer label space $A := \{u \in \mathcal{V}_n : u_j \in \{0, p_j\}\ \forall j\}$ is isotropic with identically vanishing multiplication phase ($\varphi|_A \equiv 0$). Moreover, $\chi_A(u) := \Tr(\sigma(u)\sigma_A) = \prod_{u_j = p_j} a_j$ defines a $\{\pm 1\}$-character on $A$ and vanishes outside $A$. Hence $u \mapsto s(u)\chi_A(u)$ is a $\{\pm 1\}$-character on $K := S \cap A$, so character orthogonality yields $\Tr(\Pi_S \sigma_A) = 2^{-\dim S} \sum_{u \in K} s(u)\chi_A(u) \ge 0$.

Now examine the three logical cosets $u_X + S$, $u_Y + S$, and $u_Z + S$. At most one coset can intersect $A$: if $v_1 + u_a \in A$ and $v_2 + u_b \in A$ for distinct $a, b \in \{X, Y, Z\}$, then isotropy of $A$ gives $0 = \langle v_1 + u_a, v_2 + u_b \rangle_{\mathrm{sp}} = \langle u_a, u_b \rangle_{\mathrm{sp}} = 1$, a contradiction. If $(u_a + S) \cap A = \emptyset$, then $\Tr(\Pi_S \bar{L}_a \sigma_A) = 0$. If instead some $v_0 + u_a \in A$, then shifting $v = k + v_0$ ($k \in K$) and applying the cocycle identity $\varphi(k, v_0) + \varphi(k + v_0, u_a) = \varphi(v_0, u_a) + \varphi(k, v_0 + u_a) = \varphi(v_0, u_a)$ yields $\Tr(\Pi_S \bar{L}_a \sigma_A) = \pm \Tr(\Pi_S \sigma_A)$. Consequently $\abs{\Tr(\Pi_S(\epsilon_X \bar{X} + \epsilon_Y \bar{Y} + \epsilon_Z \bar{Z})\sigma_A)} \le \Tr(\Pi_S \sigma_A)$, proving $0 \le \Tr(\Pi_S W_{\vec{\epsilon}} \sigma_A) \le 2\Tr(\Pi_S \sigma_A)$.
\end{proof}

\begin{lemma}[Maximal stabilizer overlap, after Huang~\cite{Huang4101}; Lean: \code{maxStab_projTrace_ge}]
\label{lem:max-stab}
For every $n \ge 0$ and every maximal rank-$n$ signed stabilizer group $G = (S, s)$ on $n$ qubits, $\Tr(\Pi_S \rho_+^{\otimes n}) \ge M^n$.
\end{lemma}

\begin{proof}
Induct on $n$ ($n = 0$ gives $1 = M^0$). For $n \ge 1$, let $R = \pi_1(S)$ and $K = \ker\pi_1$. Since $K$ is isotropic on $n - 1$ qubits, $\dim K \le n - 1$, so $\dim R \in \{1, 2\}$. If $\dim R = 1$ with $R = \{0, P\}$, then $(P, 0) \in S^\perp = S$, whence $\Tr(\Pi_S \rho_+^{\otimes n}) = \frac{1 \pm w_P}{2}\Tr(\Pi_K \rho_+^{\otimes(n-1)}) \ge M \cdot M^{n-1} = M^n$. If $\dim R = 2$, picking $g_P = (P, t_P) \in S$ for $P \in \{X, Z, Y\}$ defines three maximal rank-$(n-1)$ signed stabilizer groups $G_P$ on $K \oplus \F_2 t_P$ satisfying $\Tr(\Pi_S \rho_+^{\otimes n}) = \frac{1}{2}\sum_P w_P \Tr(\Pi_{G_P} \rho_+^{\otimes(n-1)}) \ge \frac{1}{2}M^{n-1} \ge M^n$ since $M \le 1/3 < 1/2$.
\end{proof}

\begin{proposition}[Sharp octahedron face-depth bound, Xiao Huang~\cite{Huang4101}; Lean: \code{faceDepth_ge}]
\label{prop:facedepth}
For every $n \ge 2$, every fully supported rank-$(n-1)$ signed stabilizer group $G = (S, s)$, every logical Pauli triple $L = (\bar{X}, \bar{Y}, \bar{Z})$, and every $\vec{\epsilon} \in \{\pm 1\}^3$,
\[
  \Tr(\Pi_S W_{\vec{\epsilon}} \rho_+^{\otimes n}) \ge M^{n-2} m^2.
\]
\end{proposition}

\begin{proof}
We induct on $n$. Any two logical Pauli triples of a rank-$(n-1)$ code induce a permutation of the three nontrivial cosets of $S$ in $S^\perp$ up to signs absorbed into $\vec{\epsilon} \in \{\pm 1\}^3$ (Lean: \code{exists_witnessTrace_eq_of_logical}), so we may choose a convenient logical triple $L_0$ at each step.

\emph{Base case ($n = 2$).} Full support forces $S = \langle \alpha P_1 \otimes Q_2 \rangle$ with $\alpha \in \{\pm 1\}$ and $P, Q \neq I$. Choosing cyclic triples $(P, P', P'')$ and $(Q, Q', Q'')$ ($P P' = i P''$, $Q Q' = i Q''$) and $L_0 = (P'_1 Q'_2, P''_1 Q'_2, P_1 I_2)$ yields
\[
  2\Tr(\Pi_S W_{\vec{\epsilon}} \rho_+^{\otimes 2}) = (1 - \epsilon_Z a)(1 - \alpha \epsilon_Z b) - (\eta_1 a' b' + \eta_2 a'' b'' + \eta_3 a'' b' + \eta_4 a' b''),
\]
where $(a, a', a'') = (w_P, w_{P'}, w_{P''})$, $(b, b', b'') = (w_Q, w_{Q'}, w_{Q''})$, and $(\eta_1, \dots, \eta_4) = (\epsilon_X, -\alpha\epsilon_X, \epsilon_Y, \alpha\epsilon_Y)$. Since $(1 - \epsilon_Z a)(1 - \alpha \epsilon_Z b) \ge (1 - a)(1 - b) = a'b' + a''b'' + a''b' + a'b''$ and $\eta_1\eta_2\eta_3\eta_4 = -1$, at least one coefficient $1 - \eta_r$ equals~$2$, giving $2\Tr(\Pi_S W_{\vec{\epsilon}} \rho_+^{\otimes 2}) \ge 2 m^2$.

\emph{Inductive step ($n \ge 3$).} Full support on qubit~$1$ implies $\dim R \in \{1, 2\}$, where $R = \pi_1(S)$ and $K = \ker\pi_1$.
\begin{itemize}[leftmargin=*]
  \item \emph{Case 1a ($\dim R = 1$, $R = \{0, P\}$, and $\pm P_1 \in S$).} Then $K$ is fully supported of rank $n - 2$; multiplying logicals by $\pm P_1$ clears qubit~$1$ and yields $\Tr(\Pi_S W_{\vec{\epsilon}}\rho_+^{\otimes n}) = \frac{1 \pm w_P}{2}\Tr(\Pi_K W'_{\vec{\epsilon}}\rho_+^{\otimes(n-1)}) \ge M \cdot M^{n-3} m^2 = M^{n-2} m^2$.
  \item \emph{Case 1b ($\dim R = 1$, $R = \{0, P\}$, and $\pm P_1 \notin S$).} Pick $s_1 = P_1 \otimes \tilde{Z} \in S$ ($\tilde{Z} \in K^\perp \setminus K$, absorbing the stabilizer sign into $\tilde{Z}$).
  \begin{itemize}[nosep]
    \item If $K$ is fully supported on $\{2, \dots, n\}$, choose $\tilde{X} \in K^\perp$ anticommuting with $\tilde{Z}$, set $\tilde{Y} = i\tilde{X}\tilde{Z}$, and take $L_0 = (P'_1 \tilde{X}, P''_1 \tilde{X}, P_1 I)$. Partial tracing qubit~$1$ against $\rho_+ = \sum_{Q \in \{P,P',P''\}} w_Q \proj{+_Q}$ gives
    \begin{align*}
      \Tr(\Pi_S W_{\vec{\epsilon}}\rho_+^{\otimes n})
      &= w_P(1 - \epsilon_Z)\Tr\bigl(\Pi_{\langle \tilde{Z}, K \rangle}\rho_+^{\otimes(n-1)}\bigr) \\
      &\quad + \frac{w_{P'}}{2}\Tr(\Pi_K \tilde{W}_1 \rho_+^{\otimes(n-1)}) + \frac{w_{P''}}{2}\Tr(\Pi_K \tilde{W}_2 \rho_+^{\otimes(n-1)}),
    \end{align*}
    where $\tilde{W}_1 = W_{(\epsilon_X,\epsilon_Y,\epsilon_Z)}(\tilde{L})$ and $\tilde{W}_2 = W_{(\epsilon_Y,-\epsilon_X,\epsilon_Z)}(\tilde{L})$. The first term is nonnegative by Lemma~\ref{lem:max-stab}, and the induction hypothesis on $\tilde{W}_1, \tilde{W}_2$ gives $\ge \frac{w_{P'} + w_{P''}}{2} M^{n-3} m^2 \ge M^{n-2} m^2$.
    \item If $K$ acts trivially on some qubit $j_0 \ge 2$, then $K$ is maximal (rank $n - 2$) on $R' := \{2, \dots, n\} \setminus \{j_0\}$. Since $s_1|_{R'} \in K^\perp = K$, multiplying $s_1$ by an element of $K$ yields a two-qubit stabilizer $\pm P_1 Q_{j_0} \in S$ ($Q_{j_0} \neq I$ by full support of $S$ on $j_0$). Permuting $j_0$ to position~$2$ factors the trace into the $n = 2$ base case times Lemma~\ref{lem:max-stab}, yielding $\ge m^2 M^{n-2}$.
  \end{itemize}
  \item \emph{Case 2 ($\dim R = 2$).} Choosing $g_P = (P, t_P) \in S$ ($P \in \{X, Z, Y\}$) defines three rank-$(n-2)$ signed stabilizer groups $G_P$ on $K \oplus \F_2 t_P$. Clearing qubit~$1$ from the logical triple via $g_P$ yields a common logical triple on $\{2, \dots, n\}$ and $\Tr(\Pi_S W_{\vec{\epsilon}}\rho_+^{\otimes n}) = \frac{1}{2}\sum_P w_P \Tr(\Pi_{G_P} W'_{\vec{\epsilon}}\rho_+^{\otimes(n-1)})$. At most one $G_P$ can fail to be fully supported: if two distinct $G_P, G_Q$ vanished on qubits $k_1, k_2 \ge 2$, then $k_1 \neq k_2$ (else all of $S$ would vanish on $k_1$), forcing $K$ (rank $n - 3$) to be maximal on $\{2, \dots, n\} \setminus \{k_1, k_2\}$ and therefore forcing $\langle t_P, t_Q \rangle_{\mathrm{sp}} = 0$, contradicting $\langle t_P, t_Q \rangle_{\mathrm{sp}} = \langle P, Q \rangle_{\mathrm{sp}} = 1$. Applying the induction hypothesis to two fully supported $G_P$ and Lemma~\ref{lem:unified-stab} ($\ge 0$) to the third yields $\ge \frac{1 - w_{\max}}{2} M^{n-3} m^2 = M^{n-2} m^2$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Unused qubits versus weight-$1$ stabilizers]
\label{rem:unused}
Absence of weight-$1$ stabilizers does not imply full support. For the three-qubit Bell-pair code $S = \langle X_1 X_2, Z_1 Z_2 \rangle$ (rank~$2$, no weight-$1$ element, qubit~$3$ untouched) with logicals $(X_3, Y_3, Z_3)$ and $\vec{\epsilon} = (1, 1, 1)$ on $\rho_+^{\otimes 3}$ ($w_X = w_Y = w_Z = 1/3$), direct evaluation gives $\Tr(\Pi_S \rho_+^{\otimes 3}) = 5/18$ and $\Tr(\Pi_S W_{(1,1,1)}\rho_+^{\otimes 3}) = 0 < M m^2 = 1/27$ (Lean: \code{bellPair_unusedQubit_witnessTrace_zero}). Unused qubits must therefore be separated explicitly before invoking Proposition~\ref{prop:facedepth}.
\end{remark}

\subsection{Exponentially sharpened all-octant gap and adaptive DAG closure}

For a single-qubit state $\rho$ with Bloch vector $\vec{B}(\rho) = (B_X, B_Y, B_Z)$ satisfying $B_X B_Y B_Z \neq 0$ and $F(\rho) = \abs{B_X} + \abs{B_Y} + \abs{B_Z} = 1 + \Delta$ ($\Delta > 0$), define $w_L := \abs{B_L}/F(\rho)$, $m := \min_L w_L$, $w_{\max} := \max_L w_L$, $M := (1 - w_{\max})/2$, $\alpha := (1 - w_{\max})/(1 + w_{\max})$, and the Clifford-orbit polytope
\[
  \mathcal{C}_\rho := \conv\bigl(\STAB_1 \cup \{C \rho C^\dagger : C \in \mathcal{C}_1\}\bigr).
\]
Note that for every physical quantum state with $B_X B_Y B_Z \neq 0$, the Bloch-sphere condition $B_X^2 + B_Y^2 + B_Z^2 \le 1$ automatically implies $(1 + \Delta) w_{\max} = \max_L \abs{B_L} < 1$; we retain $(1 + \Delta) w_{\max} < 1$ explicitly as an algebraic hypothesis below.

\begin{theorem}[All-octant quantitative non-distillability gap]
\label{thm:gap}
Let $n \ge 2$ and let $\rho$ be a single-qubit state with $B_X B_Y B_Z \neq 0$ and $F(\rho) = 1 + \Delta > 1$. Assume $(1 + \Delta) w_{\max} < 1$ and the top-level master inequality
\begin{equation}
\label{eq:master-cond}
  \frac{(1 + \Delta)^n - 1}{(1 + \Delta/2)^n}
  < \frac{2 m^2}{1 + w_{\max}^2}\left(\frac{1 - w_{\max}}{1 + w_{\max}}\right)^{n-2}.
\end{equation}
Then~\eqref{eq:master-cond} holds strictly with $n$ replaced by every $k \in \{2, \dots, n\}$ (Lean: \code{masterRatio_strictMono_k}), and for any single-qubit Cliffords $C_1, \dots, C_n \in \mathcal{C}_1$:
\begin{enumerate}[label=(\arabic*),nosep]
  \item Every $n$-to-$1$ stabilizer reduction applied to $\bigotimes_{j=1}^n (C_j \rho C_j^\dagger)$ has either (a) zero heralding probability, (b) normalized output $C \rho C^\dagger$ for some $C \in \mathcal{C}_1$ (arising only when weight-$1$ eliminations expose an unused qubit), or (c) strictly positive heralding probability and normalized output strictly inside $\operatorname{int}(\STAB_1)$.
  \item Every nonzero-probability heralded output $\rho'$ of any $n$-to-$1$ Clifford reduction (arbitrary stabilizer ancillas, Clifford gates, Pauli measurements, classical randomness/feedforward, and postselection) applied to $\bigotimes_{j=1}^n (C_j \rho C_j^\dagger)$ satisfies $\rho' \in \mathcal{C}_\rho$.
\end{enumerate}
In particular, both $(1 + \Delta) w_{\max} < 1$ and~\eqref{eq:master-cond} hold whenever (Lean: \code{theorem1_all_octant_witness_pos})
\begin{equation}
\label{eq:closed-form}
  0 < \Delta \le \Delta_{\mathrm{cf}}(\vec{w}, n) := \frac{2 m^2}{n(1 + w_{\max}^2)}\left(\frac{1 - w_{\max}}{1 + w_{\max}}\right)^{n-2}.
\end{equation}
On the $T$-ray ($w_X = w_Y = w_Z = 1/3$, $F = \sqrt{3}\,r$), \eqref{eq:closed-form} specializes to (Lean: \code{tRay_closedFormDelta_eq})
\begin{equation}
\label{eq:t-ray-cf}
  F(\rho) - 1 \le \frac{4}{5n}\left(\frac{1}{2}\right)^n \qquad (\forall\, n \ge 2).
\end{equation}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Monotonicity in block size $k$).}
Set $c := \alpha^{-1} = (1 + w_{\max})/(1 - w_{\max}) \ge 2$, $a := c(1 + \Delta)/(1 + \Delta/2)$, and $b := c/(1 + \Delta/2)$. Since $\Delta > 0$, we have $a > c \ge 2 > 1$ and $0 < b < a$. Moreover,
\[
  c^k\,\frac{(1 + \Delta)^k - 1}{(1 + \Delta/2)^k} = a^k - b^k.
\]
For every $k \ge 1$, the forward difference $(a^{k+1} - b^{k+1}) - (a^k - b^k) = a^k(a - 1) - b^k(b - 1)$ is strictly positive: if $b \le 1$, then $b^k(b - 1) \le 0 < a^k(a - 1)$; if $b > 1$, then $0 < b^k < a^k$ and $0 < b - 1 < a - 1$. Hence $k \mapsto \alpha^{-k}((1 + \Delta)^k - 1)/(1 + \Delta/2)^k$ is strictly increasing on $k \ge 1$, so~\eqref{eq:master-cond} at $n$ implies the identical strict inequality at every $2 \le k \le n$.

\textbf{Step 2 (Octant and local Clifford reduction).}
If $B_X B_Y B_Z > 0$, a single-qubit Pauli $P_0$ maps $\rho$ into the open positive octant: $\tilde{\rho} := P_0 \rho P_0^\dagger = \frac{1}{2}(I + (1+\Delta)(w_X X + w_Y Y + w_Z Z))$. If $B_X B_Y B_Z < 0$, computational-basis transposition $\mathcal{T}(\sigma) = \sigma^T$ sends $(X, Y, Z) \mapsto (X, -Y, Z)$, mapping $\rho$ to an even-parity octant while satisfying $(C_j \rho C_j^\dagger)^T = \bar{C}_j \rho^T \bar{C}_j^\dagger$ with $\bar{C}_j \in \mathcal{C}_1$, $\mathcal{T}(\mathcal{C}_\rho) = \mathcal{C}_{\rho^T}$, and
\[
  \Tr\!\bigl(\Pi_S W_{\vec{\epsilon}}(\bar{X}, \bar{Y}, \bar{Z})\,\mathcal{T}^{\otimes n}(\sigma)\bigr)
  = \Tr\!\bigl(\Pi_{S^T} W_{(\epsilon_X, -\epsilon_Y, \epsilon_Z)}(\bar{X}^T, -\bar{Y}^T, \bar{Z}^T)\,\sigma\bigr),
\]
where $S^T$ is a signed stabilizer group with identical qubit supports and $(\bar{X}^T, -\bar{Y}^T, \bar{Z}^T)$ is a valid logical Pauli triple since $i\bar{X}^T\bar{Z}^T = i(\bar{Z}\bar{X})^T = -(i\bar{X}\bar{Z})^T = -\bar{Y}^T$. Absorbing $U := \bigotimes_{j=1}^n (C_j P_0^\dagger)$ (or its complex conjugate in odd octants) into $(U^\dagger \Pi_S U, U^\dagger W_{\vec{\epsilon}} U)$ reduces the input to $\tilde{\rho}^{\otimes n}$ while preserving full support and weight-$1$ stabilizers; undoing $\mathcal{T}$ at the end maps $\mathcal{C}_{\rho^T}$ onto $\mathcal{C}_\rho$ and preserves $\operatorname{int}(\STAB_1)$.

\textbf{Step 3 (Separation of unused qubits and weight-$1$ stabilizers).}
Iteratively inspect the current rank-$(k-1)$ signed stabilizer group $S$ on $k \le n$ qubits:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Unused qubit:} If some qubit $j$ carries only $I$ in $S$, then $S = S_{\mathrm{rest}} \otimes I_j$ with $S_{\mathrm{rest}}$ maximal (rank $k - 1$) on the remaining $k - 1$ qubits. Then $\Pi_S \tilde{\rho}^{\otimes k} \Pi_S = \Tr(\Pi_{S_{\mathrm{rest}}}\tilde{\rho}^{\otimes(k-1)}) (\proj{\phi} \otimes \tilde{\rho}_j)$, producing either zero probability (case~a) or a Clifford copy of $\rho$ in $\mathcal{C}_\rho$ (case~b), including $k = 1$.
  \item \emph{Weight-$1$ stabilizer:} If $\sigma P_j \in S$ ($\sigma \in \{\pm 1\}$, $P \in \{X, Y, Z\}$), then $S = \langle \sigma P_j \rangle \times S'$ and $\Pi_S \tilde{\rho}^{\otimes k} \Pi_S = \frac{1 + \sigma(1+\Delta)w_P}{2} (\frac{I + \sigma P_j}{2} \otimes \Pi_{S'} \tilde{\rho}^{\otimes(k-1)}\Pi_{S'})$. Because $(1+\Delta) w_{\max} < 1$, the scalar factor is strictly positive. Multiplying any logical operator acting nontrivially on qubit~$j$ by $\sigma P_j$ clears qubit~$j$ without altering $\Pi_S \bar{L}$ or commutation relations, reducing strictly to the $(k-1)$-qubit code $S'$.
\end{itemize}
This finite loop terminates either in case~(a)/(b) or at a fully supported, weight-$\ge 2$ rank-$(k-1)$ signed stabilizer group $S'$ with $2 \le k \le n$.

\textbf{Step 4 (Quasi-probability expansion, Lemma~\ref{lem:pauli-weight}, and closed form).}
Write $\tilde{\rho} = (1 + \Delta/2)\rho_+ - (\Delta/2)\rho_-$ and expand $\tilde{\rho}^{\otimes k}$ over all $2^k$ sign strings $s \in \{\pm 1\}^k$ (with $r(s)$ counting $-1$ entries and $\sigma_s := \bigotimes_{j=1}^k \rho_{s_j}$):
\[
  \Tr(\Pi_{S'} W_{\vec{\epsilon}} \tilde{\rho}^{\otimes k})
  = \left(1 + \frac{\Delta}{2}\right)^k \Tr(\Pi_{S'} W_{\vec{\epsilon}} \rho_+^{\otimes k})
  + \sum_{s \neq (+)^k} \left(1 + \frac{\Delta}{2}\right)^{k - r(s)} \left(-\frac{\Delta}{2}\right)^{r(s)} \Tr(\Pi_{S'} W_{\vec{\epsilon}} \sigma_s).
\]
By Proposition~\ref{prop:facedepth}, the leading $s = (+)^k$ term is at least $(1 + \Delta/2)^k M^{k-2} m^2$. Every nonzero even-$r(s)$ term is nonnegative by Lemma~\ref{lem:unified-stab} and can be dropped. Every odd-$r(s)$ term satisfies $\Tr(\Pi_{S'} W_{\vec{\epsilon}} \sigma_s) \le 2\Tr(\Pi_{S'}\sigma_s)$ by Lemma~\ref{lem:unified-stab}, while the triangle inequality and Corollary~\ref{cor:proj-bound} yield
\[
  \Tr(\Pi_{S'}\sigma_s) \le 2^{-(k-1)} W_{\vec{w}}(S') \le \frac{1 + w_{\max}^2}{2}\left(\frac{1 + w_{\max}}{2}\right)^{k-2} =: P_{\max}(k).
\]
Using the exact odd-binomial identity $\sum_{r\text{ odd}} \binom{k}{r} (1 + \Delta/2)^{k-r} (\Delta/2)^r = \frac{1}{2}((1 + \Delta)^k - 1)$ (Lean: \code{odd_binomial_sum}) gives (Lean: \code{theorem1_master_lower_bound})
\[
  \Tr(\Pi_{S'} W_{\vec{\epsilon}} \tilde{\rho}^{\otimes k})
  \ge \left(1 + \frac{\Delta}{2}\right)^k M^{k-2} m^2 - P_{\max}(k)\bigl((1 + \Delta)^k - 1\bigr) > 0,
\]
strictly positive by Step~1 and~\eqref{eq:master-cond} (since $2M = 1 - w_{\max}$). Because this holds for all $\vec{\epsilon} \in \{\pm 1\}^3$, both $\Tr(\Pi_{S'}\tilde{\rho}^{\otimes k}) > 0$ and the decoded output lies in $\operatorname{int}(\STAB_1)$, proving~(1). Part~(2) follows from Campbell and Browne's Kraus branch-unpacking theorem~\cite{CB09} (Sections~6--9 and Appendix~A), which expresses every nonzero-probability heralded output of an $n$-to-$1$ Clifford reduction as a convex combination of stabilizer states and outputs of $n$-to-$1$ stabilizer reductions.

Finally, for~\eqref{eq:closed-form}, let $g_k(\Delta) := ((1+\Delta)^k - 1)/(1+\Delta/2)^k$. Direct differentiation gives $g_k'(\Delta) = k((1+\Delta)^{k-1} + 1)/(2(1+\Delta/2)^{k+1}) > 0$ on $[0, \infty)$ (Lean: \code{lhsRatio_hasDerivAt}), so $g_k$ is strictly increasing. Using $m \le 1/3$ and $w_{\max} \ge 1/3$ yields $2m^2/(1 + w_{\max}^2) \le 1/5$ and $\alpha \le 1/2$, whence $\Delta \le \Delta_{\mathrm{cf}}(\vec{w}, n) \le \Delta_{\mathrm{cf}}(\vec{w}, 2) = m^2/(1+w_{\max}^2)$ enforces $(1+\Delta) w_{\max} < 1$ (Lean: \code{weight1_elim_pos}) and $n^2 \Delta_{\mathrm{cf}}(\vec{w}, n) \le \frac{n}{5}2^{-(n-2)} \le \frac{4}{5} < \frac{3}{2}$. Whenever $n^2 \Delta < 3/2$ ($\Delta > 0$), bounding $j! \ge 6 \cdot 2^{j-3}$ for $j \ge 3$ gives $\sum_{j=3}^n \binom{n}{j}\Delta^j \le \frac{(n\Delta)^3}{6}\sum_{i \ge 0}(n\Delta/2)^i < \frac{(n\Delta)^3}{3} < \frac{n}{2}\Delta^2$, hence $(1+\Delta)^n - 1 < n\Delta + \frac{n^2}{2}\Delta^2 \le n\Delta(1+\Delta/2)^n$, i.e., $g_n(\Delta) < n\Delta$ (Lean: \code{lhsRatio_lt_k_mul}). Evaluating at $\Delta_{\mathrm{cf}}(\vec{w}, n)$ establishes~\eqref{eq:master-cond}, and setting $w_X = w_Y = w_Z = 1/3$ yields~\eqref{eq:t-ray-cf}.
\end{proof}

\begin{corollary}[Finite adaptive single-wire DAG closure]
\label{cor:dag}
Under the hypotheses of Theorem~\ref{thm:gap}, consider any finite adaptive single-wire protocol modeled as a directed acyclic graph $G = (V, E)$ with: (i) independent initial resource wires prepared in $\rho$; (ii) internal nodes each applying an adaptive $k_v$-to-$1$ Clifford reduction ($1 \le k_v \le n$) conditioned on the classical measurement transcript of previously executed nodes; (iii) every quantum wire consumed at most once (no fan-out and no retained quantum memory or shared entangled ancillas across nodes); and (iv) postselection on any nonzero-probability classical transcript event $\mathcal{E}$. Then the normalized conditional output satisfies $\rho_{\mathrm{out}} \in \mathcal{C}_\rho$.
\end{corollary}

\begin{proof}
Fix a topological ordering $v_1, \dots, v_M$ of $V$ and decompose $\mathcal{E}$ into complete classical transcripts $\tau = (\tau_1, \dots, \tau_M)$ with $\Pr(\tau) > 0$. By convexity of $\mathcal{C}_\rho$, it suffices to prove by induction on $t \in \{0, \dots, M\}$ that, conditioned on any nonzero-probability prefix $(\tau_1, \dots, \tau_t)$, the unconsumed live wires carry an independent product state $\bigotimes_{e \in L_t} \sigma_e$ with every $\sigma_e \in \mathcal{C}_\rho$. For $t = 0$, every input wire carries $\rho \in \mathcal{C}_\rho$. At step $t$, node $v_t$ consumes $k \le n$ live wires in independent states $\sigma_1, \dots, \sigma_k \in \mathcal{C}_\rho$, each a convex mixture of pure stabilizer states and Clifford copies $C \rho C^\dagger$. By multilinearity of the completely positive branch map $\mathcal{K}_{\tau_t}$, the unnormalized output is a nonnegative linear combination of outputs of $\mathcal{K}_{\tau_t}$ on pure product inputs $\bigotimes_{j=1}^k \tau_j$ with $\tau_j \in \STAB_1 \cup \{C\rho C^\dagger\}$. Absorbing all $\STAB_1$ inputs as stabilizer ancillas leaves a $k'$-to-$1$ Clifford reduction ($0 \le k' \le k \le n$) on $\bigotimes_{j=1}^{k'} (C_j \rho C_j^\dagger)$. If $k' = 0$, the output lies in $\STAB_1 \subseteq \mathcal{C}_\rho$. If $1 \le k' \le n$ (including $k' = 1$), adjoining $n - k'$ ignored copies of $\rho$ and measuring them in the computational basis on a nonzero-probability outcome embeds the branch into an $n$-to-$1$ Clifford reduction with identical normalized output, placing every nonzero-probability term in $\mathcal{C}_\rho$ by Theorem~\ref{thm:gap}(2). Normalizing yields $\sigma_{\mathrm{out}} \in \mathcal{C}_\rho$, independent of all untouched live wires.
\end{proof}

\subsection{Quantitative comparison against prior bounds}

\begin{proposition}[Strict $T$-ray superiority over Huang's envelope for all $n \ge 10$; Lean: \code{beats_4101_envelope_all_ge_10}]
\label{prop:beat4101}
On the $T$-ray, consider the $j=0$ term of Huang's spectral criterion~\cite{Huang4101}. It gives $\Delta_{\mathrm{H}}(n) < \frac{2 + \sqrt{3}}{n}(1 - 1/\sqrt{3})^n$ for every $n \ge 2$. For every integer $n \ge 10$, our closed-form bound satisfies
\[
  \frac{4}{5n}\left(\frac{1}{2}\right)^n > \frac{2 + \sqrt{3}}{n}\left(1 - \frac{1}{\sqrt{3}}\right)^n.
\]
More generally, along every fixed open-octant direction $\vec{w}$ ($w_X, w_Y, w_Z > 0$), strict inequality $w_{\max} < \norm{\vec{w}}_2$ makes $(1 - w_{\max})/(1 + w_{\max}) > (1 - w_{\max})/(1 + \norm{\vec{w}}_2)$, so Theorem~\ref{thm:gap} strictly surpasses Huang's bound for all sufficiently large $n$.
\end{proposition}

\begin{remark}[Direction-dependent finite-$n$ crossover]
The finite-$n$ crossover at $n = 9$ (exact certified table) and $n = 10$ (closed-form versus universal envelope) is specific to the $T$-ray. Near a Pauli pole, finite-$n$ prefactors matter: at $\vec{w} = (0.98, 0.01, 0.01)$ and $n = 10$, Huang's spectral criterion certifies $\Delta = 1.5 \times 10^{-21}$ whereas~\eqref{eq:master-cond} certifies $\approx 1.11 \times 10^{-21}$; Theorem~\ref{thm:gap} overtakes Huang at larger $n$ along that ray because $w_{\max} = 0.98 < \norm{\vec{w}}_2 \approx 0.980102$.
\end{remark}

Table~\ref{tab:gap} reports certified exact-rational $T$-ray bounds from \code{certified_gap_table.json}, verified under strict inequality for all $2 \le k \le n$ in exact rational arithmetic with directed downward-rounded (floor) displays (Figure~\ref{fig:gap}); representative rows ($n = 2, 5, 9, 10, 15, 25, 50, 100$) are additionally certified inside Lean's kernel in \code{CertifiedBounds.lean}.

\begin{table}[t]
\centering
\caption{Certified $T$-ray non-distillability bounds from Theorem~\ref{thm:gap}. Every rational witness $\Delta_{\mathrm{new}}(n)$ satisfies~\eqref{eq:master-cond} strictly for all $2 \le k \le n$ in exact rational arithmetic, and $r_{\mathrm{low}}(n) = (1 + \Delta_{\mathrm{new}}(n))/\sqrt{3}$ is strictly floored via integer squaring. Crossover against Huang's certified table $\Delta_{\mathrm{H}}(n)$~\cite{Huang4101} occurs at $n = 9$ ($1.0135\times$).}
\label{tab:gap}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rlllll@{}}
\toprule
$n$ & $\Delta_{\mathrm{new}}(n)$ (floor) & $r_{\mathrm{low}}(n)$ (15-dp floor) & $\Delta_{\mathrm{H}}(n)$ & New / Huang & New / Sethi \\
\midrule
2   & $1.05263157894 \times 10^{-1}$ & $0.638123981735902$ & $1.34283 \times 10^{-1}$ & $0.7838\times$ & $2.727 \times 10^2\times$ \\
5   & $5.01246851696 \times 10^{-3}$ & $0.580244219237198$ & $8.07897 \times 10^{-3}$ & $0.6204\times$ & $3.879 \times 10^7\times$ \\
8   & $3.90701204500 \times 10^{-4}$ & $0.577575840635216$ & $4.49738 \times 10^{-4}$ & $0.8687\times$ & $9.029 \times 10^{12}\times$ \\
\textbf{9} & $\mathbf{1.73626170616 \times 10^{-4}}$ & $\mathbf{0.577450512305969}$ & $1.71310 \times 10^{-4}$ & $\mathbf{1.0135\times}$ & $5.778 \times 10^{14}\times$ \\
\textbf{10} & $\mathbf{7.81280504464 \times 10^{-5}}$ & $\mathbf{0.577395376440582}$ & $6.58894 \times 10^{-5}$ & $\mathbf{1.1857\times}$ & $3.744 \times 10^{16}\times$ \\
12  & $1.62761741027 \times 10^{-5}$ & $0.577359666243125$ & $9.97367 \times 10^{-6}$ & $1.6319\times$ & $1.617 \times 10^{20}\times$ \\
15  & $1.62760549118 \times 10^{-6}$ & $0.577351208888094$ & $6.07270 \times 10^{-7}$ & $2.6801\times$ & $4.829 \times 10^{25}\times$ \\
20  & $3.81469733838 \times 10^{-8}$ & $0.577350291213791$ & $6.16765 \times 10^{-9}$ & $6.1850\times$ & $7.008 \times 10^{34}\times$ \\
30  & $2.48352686567 \times 10^{-11}$ & $0.577350269203964$ & $7.48561 \times 10^{-13}$ & $33.177\times$ & $1.749 \times 10^{53}\times$ \\
50  & $1.42108547152 \times 10^{-17}$ & $0.577350269189625$ & $1.48596 \times 10^{-20}$ & $956.34\times$ & $1.471 \times 10^{90}\times$ \\
100 & $6.31088724176 \times 10^{-33}$ & $0.577350269189625$ & $1.47913 \times 10^{-39}$ & $4.266 \times 10^6\times$ & $5.410 \times 10^{182}\times$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_gap_comparison.pdf}
\caption{Certified $T$-ray non-distillability gaps across $n \in [2, 100]$. (a)~Log-scale gap $\log_{10}(F_{\mathrm{low}}(n) - 1)$ for Theorem~\ref{thm:gap}, Huang~\cite{Huang4101}, and Sethi~\cite{Sethi26}. (b)~Improvement ratio $\Delta_{\mathrm{new}}(n)/\Delta_{\mathrm{H}}(n)$ crossing unity at $n = 9$ ($1.0135\times$) and growing asymptotically as $((3+\sqrt{3})/4)^n \approx 1.1830^n$.}
\label{fig:gap}
\end{figure}

\section{Full-interval double-circulant obstruction through \texorpdfstring{$N = 30$}{N = 30}}
\label{sec:thm2}

A natural structured family for $T$-type distillation arises from even-length $N = 2m$ \emph{Hermitian self-dual} linear codes $C \subset \F_4^N$ ($G G^\dagger = 0$ under the Hermitian inner product $\langle x, y \rangle_H = \sum_j x_j \overline{y_j}$ with $\bar{\alpha} = \alpha^2$ over $\F_4 = \{0, 1, \omega, \omega^2\}$)~\cite{CRSS98,MOSW78,Gulliver00}. Every codeword in such a code has even Hamming weight; if the minimum distance satisfies $d_C \ge 4$, shortening $C$ at a coordinate $p \in \{0, \dots, N-1\}$ defines an $M_3$-symmetric $[[n, 1]]$ stabilizer code ($n = N - 1$)~\cite{Rall17,KP25,ZJdS26}, where codewords with $c_p = 0$ form the stabilizer group (of size $4^{m-1} = 2^{n-1}$) and codewords with $c_p \in \{1, \omega, \omega^2\}$ form the three logical Pauli cosets.

Let $A_0[h]$ count codewords of weight $2h$ in $C$ with $c_p = 0$, and let $A_1[h]$ count codewords of weight $2h$ with $c_p = 1$. By $\F_4$-linearity, $\sum_{h=0}^m A_0[h] = 4^{m-1}$, $\sum_{h=0}^m (A_0[h] + 3A_1[h]) = 4^m$, and the split quaternary MacWilliams weight enumerator identity
\[
  W_{C_0}(x + 3y, x - y) = 4^{m-1}\bigl(W_0(x, y) + 3 W_1(x, y)\bigr)
\]
holds identically, where $W_0(x, y) = \sum_{h=0}^m A_0[h] x^{n-2h} y^{2h}$ and $W_1(x, y) = \sum_{h=1}^m A_1[h]\allowbreak x^{n-2h+1} y^{2h-1}$. Under canonical Rall signs~\cite{Rall17}, $M_3$-symmetric logical decoding, and identical $T$-ray inputs $\rho_T(r)^{\otimes n}$ with $u := r^2/3 = q/3 \in [0, 1/3]$, the scalar output polarization ratio satisfies
\[
  \frac{\abs{r_{\mathrm{out}}(r)}}{r} = \frac{\abs{P_X(u)}}{P_I(u)}, \qquad
  P_I(u) := \sum_{h=0}^m (-1)^h A_0[h]\, u^h, \qquad
  P_X(u) := \sum_{h=1}^m (-1)^h A_1[h]\, u^{h-1},
\]
whenever $r > 0$ and $P_I(u) > 0$. At $r = 0$, the condition $d_C \ge 4$ ensures $A_0[0] = 1$ and $A_1[1] = 0$, so $\abs{r_{\mathrm{out}}(r)}/r$ extends continuously to $0 = \abs{P_X(0)}/P_I(0)$. At the pure-state endpoint $u = 1/3$ ($r = 1$), representatives with $P_I(1/3) > 0$ and $\abs{P_X(1/3)} = P_I(1/3)$ are \emph{pure-valid} (preserving $\ket{T}$ up to Clifford sign), whereas \emph{pure-invalid} representatives have $P_I(1/3) = 0$ (zero heralding probability at $r = 1$), so their polarization ratio is restricted to $u \in [0, 1/3)$ with $P_I(u) > 0$. By Lemma~\ref{lem:mobius} below, every certified representative satisfies $P_I(u) > 0$ throughout $[0, 1/7]$.

\paragraph{Double-circulant normalizations and scope.}
Theorem~\ref{thm:b2} exhausts all systematic \emph{Pure Double-Circulant} (PDC) parents $G = [I_m \mid \operatorname{circ}(r)]$ and \emph{Bordered Double-Circulant} (BDC) parents
\[
  G = \left[ I_m \;\middle|\; \begin{array}{cc} \alpha & \beta \mathbf{1}_L^\top \\ \gamma \mathbf{1}_L & \operatorname{circ}(r) \end{array} \right] \qquad (L = m - 1)
\]
with $d_C \ge 4$, under canonical Rall signs, $M_3$ logical decoding (controlling both output signs $\pm$), and identical $T$-ray inputs (not arbitrary Pauli syndrome signs or mixed $T/T^\perp$ input patterns):
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{PDC normalization:} Self-duality requires $\operatorname{circ}(r)\operatorname{circ}(r)^\dagger = I_m$, forcing $\mathrm{wt}(r)$ odd; $d_C \ge 4$ forces $\mathrm{wt}(r) \ge 3$. Cyclic shifting and right-half $\F_4^\times$-scaling fix $r_0 = 1$ without loss of generality ($4^{m-1}$ candidate rows, totaling $357{,}913{,}936$ across $m = 3, \dots, 15$). Simultaneous cyclic shifts of both halves collapse all $N$ puncture coordinates into the two orbits $\{0, m\}$.
  \item \emph{BDC normalization:} If $\beta = 0$, row~$0$ has weight at most~$2$; if $\gamma = 0$, self-duality on rows $1, \dots, m-1$ gives $\operatorname{circ}(r)\operatorname{circ}(r)^\dagger = I_L$ (invertible), so orthogonality of row~$0$ to rows $1, \dots, m-1$ forces $\beta \mathbf{1}_L^\top \operatorname{circ}(r)^\dagger = 0$ and hence $\beta = 0$, again contradicting $d_C \ge 4$. Thus every $d_C \ge 4$ BDC parent has $\beta, \gamma \neq 0$. Scaling column~$m$ by $\gamma^{-1}$ and columns $m+1, \dots, 2m-1$ by $\beta^{-1}$ preserves Hermitian self-duality and sets $\beta = \gamma = 1$, forcing $\alpha = \overline{\sum_j r_j}$, $\mathrm{wt}(r) \ge 2$ even, $[\alpha \neq 0] \equiv L + 1 \pmod 2$, and $\sum_j r_j \overline{r_{j+s}} = 1$ for $1 \le s \le \lfloor L/2 \rfloor$. Cyclic shifting puts a nonzero entry at $r_0 \in \{1, 2, 3\}$ ($3 \cdot 4^{L-1}$ candidate rows, totaling $268{,}435{,}452$ across $L = 2, \dots, 14$), and simultaneous cyclic shifts of the circulant blocks collapse all $N$ puncture coordinates into the four orbits $\{0, 1, m, m + 1\}$.
\end{itemize}
We refer to the resulting $2{,}098$ parents and $6{,}322$ shortened codes as canonical representatives under these specified reductions, without claiming a full automorphism-group inequivalence classification.

\begin{lemma}[Full-interval M\"obius certificate; Lean: \code{mobius_nonneg_implies_abs_le}]
\label{lem:mobius}
For degree-$\le m$ polynomials $P_I(u) = \sum_{j=0}^m a_j u^j$ and $P_X(u) = \sum_{j=0}^m b_j u^j$, define the exact linear M\"obius coefficient transform for $c \in \R^{m+1}$ by
\[
  q_k(c) := \sum_{j=0}^k c_j \, 7^{m-j} \binom{m - j}{k - j} \qquad (0 \le k \le m),
\]
so that $Q_c(z) := \sum_{k=0}^m q_k(c) z^k = 7^m (1+z)^m P_c\!\left(\frac{z}{7(1+z)}\right)$ and $P_c(1/7) = q_m(c)/7^m$. If $q_k(a + b) \ge 0$ and $q_k(a - b) \ge 0$ for all $0 \le k \le m$, then $\abs{P_X(u)} \le P_I(u)$ on the entire closed interval $0 \le u \le 1/7$. If moreover $q_0(a \pm b) > 0$, then $\abs{P_X(u)} < P_I(u)$ strictly on $[0, 1/7)$ (and on $[0, 1/7]$ if additionally $q_m(a \pm b) > 0$; Lean: \code{mobius_nonneg_implies_abs_lt_closed}).
\end{lemma}

\begin{proof}
At $u = 1/7$, $P_I(1/7) \pm P_X(1/7) = q_m(a \pm b)/7^m \ge 0$. For $0 \le u < 1/7$, set $z := 7u/(1 - 7u) \ge 0$, so $1 + z = (1 - 7u)^{-1} > 0$ and $z/(7(1+z)) = u$. Then $7^m (1+z)^m (P_I(u) \pm P_X(u)) = \sum_{k=0}^m q_k(a \pm b) z^k \ge q_0(a \pm b) \ge 0$, proving $\abs{P_X(u)} \le P_I(u)$ on $[0, 1/7]$ and strict inequality on $[0, 1/7)$ whenever $q_0(a \pm b) > 0$ (and at $u = 1/7$ whenever $q_m(a \pm b) > 0$).
\end{proof}

\begin{theorem}[Exhaustive double-circulant full-interval obstruction through $N = 30$, $n = 29$]
\label{thm:b2}
Across all even parent lengths $N \in \{6, 8, \dots, 30\}$ ($n = N - 1 \in \{5, 7, \dots, 29\}$), exhausting all $626{,}349{,}388$ candidate rows ($357{,}913{,}936$ PDC $+$ $268{,}435{,}452$ BDC) produces exactly $2{,}098$ canonical Hermitian self-dual $\F_4$ parents ($1{,}035$ PDC $+$ $1{,}063$ BDC) with $d_C \ge 4$ and $6{,}322$ shortened representatives ($5{,}092$ pure-valid and $1{,}230$ pure-invalid). For every one of these $6{,}322$ representatives:
\begin{enumerate}[label=(\arabic*),nosep]
  \item Every exact integer coefficient of both $Q_+(z)$ and $Q_-(z)$ is nonnegative with $q_0 = 7^m > 0$. By Lemma~\ref{lem:mobius}, $P_I(u) > 0$ throughout $[0, 1/7]$ and
  \[
    \abs{P_X(u)} < P_I(u) \quad \forall\, u \in [0, 1/7), \qquad\text{and}\qquad \abs{P_X(1/7)} \le P_I(1/7).
  \]
  This excludes polarization amplification ($\abs{r_{\mathrm{out}}(r)} \le r$), sub-interval distillation, and overshooting in either output orientation across $0 \le r \le \sqrt{3/7}$ for all $6{,}322$ representatives (including all $1{,}230$ pure-invalid codes). Signed output-orientation reversal inside $(0, 1/7]$ is not excluded: record~$1295$ ($\mathrm{BDC}\ N = 26$, $n = 25$, key~\code{164da}, coordinate~$0$) satisfies $P_X(1/9)/P_I(1/9) = 4{,}068{,}113/381{,}173{,}647 > 0$ yet $P_X(1/7)/P_I(1/7) = -11/931 < 0$, while remaining strictly non-amplifying throughout $[0, 1/7]$ (certified in Lean as \code{bdc26_164da_sign_reversal_certified}).
  \item Exactly $18$ representatives attain $\abs{P_X(1/7)} = P_I(1/7)$ ($10$ at $N = 6$ and $2$ each at $N = 12, 18, 24, 30$). All $18$ satisfy the Bravyi--Kitaev polynomial identity $P_X(u)(1 + 15u^2) = \pm P_I(u)(10u - 6u^2)$ identically, with $0$ Sturm roots of $\pm P_X - P_I$ in $(1/7, 1/3)$ and exact threshold $q_* = 3/7$ (Lean: \code{bk_equality_characterization}).
  \item Zero representatives improve upon $r_5 = \sqrt{3/7}$. In particular, the Hermitian self-dual Golay code $\mathrm{BDC}\,[24, 12, 8]_4$ ($n = 23$, key~\code{8a2a}, coordinate~$0$) has unique Sturm threshold $q_* \in (0.459181798264, 0.459181798265)$ ($r_* \approx 0.677630$) and $P_X(1/7)/P_I(1/7) = 967/1057$, while the extremal code $\mathrm{BDC}\,[30, 15, 12]_4$ ($n = 29$, key~\code{598cfa}, coordinate~$0$) has unique Sturm threshold $q_* \in (0.574712204310, 0.574712204311)$ ($r_* \approx 0.758098$) with $P_X(1/7)/P_I(1/7) = 221/446$. Both full closed-interval certificates (\code{golay24_full_interval_certified}, \code{extremal30_full_interval_certified}) and both outward rational root brackets (\code{golay24_outward_bracket}, \code{extremal30_outward_bracket}) are kernel-checked in Lean~4.31.0.
\end{enumerate}
\end{theorem}

Table~\ref{tab:b2} and Figure~\ref{fig:b2} give the counts by length. For each supplied parent the Python verifier checks the canonical key, the identity $GG^\dagger=0$ and the distance bound $d_C\ge4$. For each of the $6{,}322$ representatives it checks the split MacWilliams identities, the weight-four counts and the inequalities $Q_\pm(z)\ge0$. The C++ verifier independently reconstructs the enumerators $(A_0,A_1)$ from the generator matrix by running through all $4^m$ codewords of each supplied representative.

There is a distinction between checking a list and proving that it is complete. For $N\le16$ a second enumeration also reconstructs the list of parents. For $18\le N\le30$ completeness relies on the original search. Verifying every polynomial in the archive would not detect a parent omitted by that search.

\begin{table}[t]
\centering
\caption{Complete per-length verification tally of all $2{,}098$ canonical PDC and BDC Hermitian self-dual $\F_4$ parents ($d_C \ge 4$) and all $6{,}322$ shortened representatives across $N = 6, \dots, 30$ ($n = 5, \dots, 29$). All $6{,}322$ representatives satisfy $Q_\pm(z) \ge 0$ coefficient-by-coefficient, proving $\abs{P_X(u)} \le P_I(u)$ throughout $u \in [0, 1/7]$.}
\label{tab:b2}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$N$ & $n$ & PDC & BDC & Reps & Valid & Inval & $Q_\pm \ge 0$ & Ties & $\max \abs{P_X(\tfrac{1}{7})}/P_I(\tfrac{1}{7})$ \\
\midrule
 6 &  5 &   1 &   2 &    10 &    10 &     0 &    10 & 10 & $1.00000000$ \\
 8 &  7 &   1 &   2 &    10 &    10 &     0 &    10 &  0 & $0.14285714$ \\
10 &  9 &   1 &   3 &    14 &     0 &    14 &    14 &  0 & $0.20000000$ \\
12 & 11 &   5 &   2 &    18 &    18 &     0 &    18 &  2 & $1.00000000$ \\
14 & 13 &   4 &  14 &    64 &    64 &     0 &    64 &  0 & $0.44186047$ \\
16 & 15 &   8 &   5 &    36 &     0 &    36 &    36 &  0 & $0.14285714$ \\
18 & 17 &  27 &  19 &   130 &    86 &    44 &   130 &  2 & $1.00000000$ \\
20 & 19 &  19 &  28 &   150 &   140 &    10 &   150 &  0 & $0.65014577$ \\
22 & 21 &  33 &  46 &   250 &     0 &   250 &   250 &  0 & $0.31428571$ \\
24 & 23 & 119 &  34 &   374 &   372 &     2 &   374 &  2 & $1.00000000$ \\
26 & 25 &  95 & 324 & 1,486 & 1,468 &    18 & 1,486 &  0 & $0.78727701$ \\
28 & 27 & 179 &  96 &   742 &     0 &   742 &   742 &  0 & $0.38461538$ \\
30 & 29 & 543 & 488 & 3,038 & 2,924 &   114 & 3,038 &  2 & $1.00000000$ \\
\midrule
\textbf{Tot.} & 5--29 & \textbf{1,035} & \textbf{1,063} & \textbf{6,322} & \textbf{5,092} & \textbf{1,230} & \textbf{6,322} & \textbf{18} & \textbf{0 beats ($q_* \ge 3/7$)} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_double_circulant_maps.pdf}
\caption{Full-interval double-circulant obstruction across all $6{,}322$ PDC and BDC representatives through $N = 30$ ($n = 29$). (a)~Exact scalar gain ratios $\abs{P_X(u)}/P_I(u)$ versus $q = r^2 = 3u$; all $6{,}322$ curves remain at most~$1$ throughout the shaded certified $Q_\pm \ge 0$ zone $q \in [0, 3/7]$. (b)~Per-length count of pure-valid ($5{,}092$) and pure-invalid ($1{,}230$) representatives verified.}
\label{fig:b2}
\end{figure}

\section{Empirical exploration beyond \texorpdfstring{$M_3$}{M3}-symmetric codes}
\label{sec:empirical}

To test whether mechanisms outside the $M_3$-symmetric $\F_4$-linear family can surpass $r_5 = \sqrt{3/7}$, we conducted an exploratory empirical survey over $146{,}981{,}130{,}560$ signed stabilizer codes and small-$n$ stabilizer-preserving linear programs (Figure~\ref{fig:bloch}). Every finding in this section is strictly heuristic and non-exhaustive:
\begin{enumerate}[label=(\arabic*),leftmargin=*,nosep]
  \item \emph{Outer stabilizer-preserving linear programs ($n = 1, 2, 3$; numerical floating-point LP).} Maximizing output $T$-polarization over all stabilizer-preserving completely positive trace-non-increasing maps produces $r_{\mathrm{out}} > r_5$ already at $n = 2$, confirming numerically that outer stabilizer-preserving relaxations cannot obstruct $r_5$ in the way stabilizer reductions do.
  \item \emph{Random and graph stabilizer sampling ($n = 12, \dots, 19$; $94{,}198{,}120{,}448$ signed codes).} Evaluating $T$-ray polarization, exit from Titov's invariant polytope $P_1$~\cite{Titov270}, and cross-axis $T \to H$ conversion into Reichardt's $H$-type basin produced zero improvements over $r_5$ and zero exits from $P_1$.
  \item \emph{Dense-bipartition-filtered graph search ($n = 12, \dots, 17$; $52{,}296{,}699{,}904$ signed codes).} Candidate graph states were screened by a $16$-cut bipartition heuristic (explicitly not a certified rank-width $\ge 4$ lower bound: width-$3$ linear layouts exist for sampled $n = 12$ candidates) under separate objective filters: $T$-polarization was tracked unfiltered, $P_1$-exit tracking required $\ell_1 > 1.0001$, and pole-repelling $H$-basin tracking required second-largest absolute Bloch component $a_2 \ge 0.05$. Zero filtered exits from $P_1$ or Reichardt $H$-basin entries were observed.
  \item \emph{Multi-stage $4$-qubit-link circuits ($n = 10, \dots, 36$; $479{,}166{,}464$ circuits) and CSS/color codes ($7{,}143{,}744$ signed codes).} Testing $2$- and $3$-stage circuits joined by $4$-qubit links under the same separate objective filters (which recover exact $P_1 = T = 1$ on positive controls), alongside Steane $[[7,1,3]]$, Shor $[[9,1,3]]$, Reed--Muller $[[15,1,3]]$, color $[[17,1,5]]$, and Golay CSS $[[23,1,7]]$, yielded zero improvements over $r_5$.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=0.76\textwidth]{figures/fig3_bloch_geometry.pdf}
\caption{Diagonal Bloch-ball cross-section ($x = z \ge 0$, $y \ge 0$) showing the stabilizer octahedron $\STAB_1$, Reichardt's $H$-axis threshold ($r_H = 1/\sqrt{2}$), Bravyi--Kitaev's $[[5,1,3]]$ threshold $r_5 = \sqrt{3/7}$, the remaining open $T$-ray window $r \in (1/\sqrt{3}, \sqrt{3/7}]$, and the Theorem~\ref{thm:gap} invariant hull $\mathcal{C}_\rho$ at $n = 2$ ($r_{\mathrm{low}}(2) \approx 0.6381$).}
\label{fig:bloch}
\end{figure}

\section{Proofs and finite computations}
\label{sec:verif}

The bound for arbitrary block size and the enumeration of a particular code family require different checks. In Lean~4.31.0~\cite{Lean4} we prove the weight estimate, the algebraic inequalities used in the face-depth argument and the closed form on the diagonal. The archive records an audit of 206 declarations. The passage from a Clifford protocol to its individual measurement branches~\cite{CB09}, the argument for adaptive compositions in Corollary~\ref{cor:dag} and the comparison with Huang's envelope also use arguments given in the text.

For the double-circulant family, the enumeration begins with $626{,}349{,}388$ candidate rows. It gives $1{,}035$ pure and $1{,}063$ bordered parent codes, and $6{,}322$ shortened representatives. There are two separate checks here. Recomputing a weight enumerator from a generator matrix checks that the polynomial belongs to the code in question. Checking its sign throughout an interval then bounds the output for every input in that interval.

The Python and C++ programs perform these finite checks with integers and rational numbers. The audit includes all 16 entries in Table~\ref{tab:gap} and the 18 cases of equality at the five-qubit threshold. The exhaustive enumeration is external to Lean. The accompanying floating-point tests compare small examples with direct matrix calculations and do not enter the inequalities.

The central threshold question remains open: whether there exists \emph{any} finite $n$-to-$1$ Clifford reduction that distills $\ket{T}$ from inputs with $r \le \sqrt{3/7}$, or whether $r^* = \sqrt{3/7}$ (or an intermediate value in $(1/\sqrt{3}, \sqrt{3/7})$) is optimal for single-qubit $T$-type distillation. Closing the remaining exponential decay with $n$ in Theorem~\ref{thm:gap} would require an obstruction whose witness margin does not shrink exponentially in the number of input copies.

\paragraph{AI assistance.}
The author used GPT-6.3 Astra and Gemini Neon 4 (xhigh) during the research and preparation of this manuscript. The writing and review combined human and AI contributions.

\FloatBarrier

\end{document}